\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\Lh}{\widehat L}
\DeclareMathOperator{\Gap}{Gap}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\title{Cyclic Block Coordinate Methods:\\ the Price of the Cycle Is Logarithmic}
\hypersetup{pdftitle={Cyclic Block Coordinate Methods: the Price of the Cycle Is Logarithmic},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Cyclic block coordinate gradient descent minimizes a convex function of $K$ blocks of variables by gradient steps in one block after the other. Let the gradient be $L$-Lipschitz, let all steps have length $1/L$, and let $R_0$ be the largest distance from a minimizer on the level set of the start. For general convex functions the known error bound after $r$ cycles is of order $K\,LR_0^2/r$; for quadratic functions it is of order $\log^2(K)\,LR_0^2/r$.
We prove the bound of order $\log^2(K)\,LR_0^2/r$ for all convex functions, and for every $r$ and $K\ge64$ we construct a quadratic function that attains this order up to a constant. So no bound of order $LR_0^2/r$ holds, as had been conjectured, and the loss is only logarithmic.
The upper bound rests on a lemma for Lipschitz maps that replaces the triangular truncation of matrices.
The same lemma improves two known cyclic methods with extrapolation, one for monotone operators and one accelerated method for convex functions: in terms of $K$ and $L$ alone, the factor $\sqrt K$ in their error bounds is replaced by $\log K$.
\end{abstract}

\section{Introduction}

Let $g:\R^N\to\R$ be convex with an $L$-Lipschitz gradient and a minimizer $x^*$, and let the coordinates be divided into $K$ blocks. \emph{Cyclic block coordinate gradient descent} with steps $1/L$ goes through the blocks in a fixed order and replaces block $k$ of the current point $x$ by
\[x^k-\frac1L\nabla_kg(x),\qquad k=1,\dots,K.\]
Let $x_r$ be the point after $r$ cycles, $g^*=g(x^*)$, and let $R_0$ be the largest distance of a point of the level set $\{g\le g(x_0)\}$ from its nearest minimizer.

Gradient descent has an error of order $LR_0^2/r$ after $r$ steps. For the cyclic method a bound of order $KLR_0^2/r$ was proved in \cite{BT}. For quadratic functions, also with separable convex terms, the factor was improved to $\log^2(2K)$ in \cite{SH}. It was conjectured there that a bound of order $LR_0^2/r$ cannot be achieved for general convex functions, and whether the gap between $K$ and the quadratic case is artificial was left as an open question.

\begin{theorem}[upper bound]\label{thm:up}
Let $m=\lceil\log_2K\rceil$. For every $r\ge1$,
\[g(x_r)-g^*\le\frac{2(1+m)^2LR_0^2}{r+4(1+m)^2}.\]
This holds for every order of the blocks, also if the order changes from cycle to cycle.
\end{theorem}

\begin{theorem}[lower bound]\label{thm:low}
For every $K\ge64$ and $r\ge1$ there are a convex quadratic function on $\R^K$ with $L$-Lipschitz gradient and a unique minimizer, and a start, such that cyclic coordinate descent with steps $1/L$ has
\[g(x_r)-g^*\ge4\cdot10^{-6}\,LR_0^2\min\Bigl\{1,\frac{\ln^2K}{r}\Bigr\}.\]
\end{theorem}

So the order of the worst case is $LR_0^2\min\{1,\log^2(K)/r\}$, for quadratic and for general convex functions. The conjecture of \cite{SH} holds as stated, already for quadratic functions, with a loss that is only logarithmic.

Two cyclic methods with an additional extrapolation step have bounds in terms of the start distance. The method of \cite{SD} solves variational inequalities with a monotone $L$-Lipschitz operator and a separable convex term. The method of \cite{LSD} is an accelerated version for convex functions. Their bounds contain a constant that comes from a Lipschitz condition on the single blocks. In terms of $K$ and $L$ alone it is at most of order $\sqrt K\,L$.

\begin{theorem}[extrapolation]\label{thm:ext}
\begin{enumerate}[(a)]
\item The method of \cite{SD} with the parameter $\lceil\log_2(K+1)\rceil L$ has after $r$ cycles a gap of at most $\lceil\log_2(K+1)\rceil L|u-x_0|^2/r$ against every comparison point $u$.
\item Let $K\ge2$. The accelerated method of \cite{LSD} with the parameter $\sqrt2\lceil\log_2K\rceil L$ has after $r$ cycles an error of at most $5\sqrt2\,\lceil\log_2K\rceil L|x^*-x_0|^2/r^2$.
\end{enumerate}
\end{theorem}

The algorithms are unchanged; only the value of their parameter is different. The gain is for operators that are not linear and functions that are not quadratic. In the linear case the finer constants of \cite{SD,LSD} are already of order $L\log K$, since they are then norms of triangular parts of a matrix.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
Method, class & Previous best bound & Bound here & Distance\\
\midrule
Steps $1/L$, quadratic & $\log^2(K)\,LR_0^2/r$ \cite{SH} & same order, attained & level set\\
Steps $1/L$, convex & $K\,LR_0^2/r$ \cite{BT,SH} & $\log^2(K)\,LR_0^2/r$, attained & level set\\
Extrapolation, monotone operators & $\sqrt K\,LR^2/r$ \cite{SD} & $\log(K)\,LR^2/r$ & start\\
Accelerated, convex & $\sqrt K\,LR^2/r^2$ \cite{LSD} & $\log(K)\,LR^2/r^2$ & start\\
\bottomrule
\end{tabular}
\caption{Orders of the error after $r$ cycles in terms of $K$ and $L$ alone.}\label{tab}
\end{table}

\paragraph{Idea.} In a cycle each block of the gradient is taken at a different point. For quadratic functions the resulting error is the strictly lower triangular part of the Hessian, applied to the step of the cycle, and the norm of a triangular part is at most of order $\log K$ times the norm of the matrix. For other functions each row belongs to a different matrix. We work with the points and not with matrices. The point used at block $k$ is reached from the start of the cycle in at most $m$ jumps over dyadic pieces of the cycle, one for each scale. At one scale the pieces are disjoint, and all blocks in a piece use the same two points, so the Lipschitz condition of the \emph{full} gradient is used once per piece. Each scale costs the length of the step of the cycle once.

\paragraph{Scope.} The constants are not optimized. The factor $2(1+m)^2$ is smaller than the factor $2(1+K)$ that follows from \cite{BT,SH} for $K\ge49$. The growth with $\log^2K$ in Theorem~\ref{thm:low} is asymptotic and not visible at practical $K$. Whether the factor $\log K$ in Theorem~\ref{thm:ext} is needed is not treated here. To our knowledge the results are new.

\section{The lemma}

\begin{lemma}\label{lem:dyadic}
Let $F:\R^N\to\R^N$ be $L$-Lipschitz, with blocks $F^1,\dots,F^K$. Let $w_1,\dots,w_{K+1}$ be points such that $w_k$ and $w_{k+1}$ differ only in block $k$, and let $D=|w_{K+1}-w_1|$.
\begin{enumerate}[(a)]
\item The vector with blocks $F^k(w_k)-F^k(w_1)$ has norm at most $\lceil\log_2K\rceil LD$.
\item The vector with blocks $F^k(w_{K+1})-F^k(w_k)$ has norm at most $\lceil\log_2(K+1)\rceil LD$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $d_k$ be the difference of $w_{k+1}$ and $w_k$ in block $k$, so $D^2=\sum_k|d_k|^2$.

(a) Let $m=\lceil\log_2K\rceil$, and extend the index set to $1,\dots,2^m$ with $d_k=0$, $F^k=0$ and constant points. For $0\le i\le m$ let $\ell_i(k)$ be the left end of the dyadic interval of length $2^{m-i}$ that contains $k$. Then $\ell_0(k)=1$ and $\ell_m(k)=k$, so
\[F^k(w_k)-F^k(w_1)=\sum_{i=1}^mY_i^k,\qquad Y_i^k=F^k(w_{\ell_i(k)})-F^k(w_{\ell_{i-1}(k)}).\]
Fix $i$. The block $Y_i^k$ vanishes unless $k$ lies in the right half $I''$ of a dyadic interval $I=I'\cup I''$ of length $2^{m-i+1}$. For all $k\in I''$ the same two points $w_a$ and $w_b$ occur, where $a$ and $b$ are the left ends of $I''$ and $I'$. Hence
\[\sum_{k\in I''}|Y_i^k|^2\le|F(w_a)-F(w_b)|^2\le L^2|w_a-w_b|^2=L^2\sum_{j\in I'}|d_j|^2 .\]
The intervals $I$ are disjoint, so $|Y_i|\le LD$. Add the $m$ scales.

(b) Take dyadic intervals of the indices $1,\dots,K+1$ of the points, extended to a power of two, and compare right ends. For $I=I'\cup I''$ and $k\in I'$ the two points are $w_{e'}$ and $w_{e''}$ with the right ends $e'$ of $I'$ and $e''$ of $I''$. They differ only in the blocks $e',\dots,e''-1$, which lie in $I$. So the sums over different $I$ are again disjoint, and there are $\lceil\log_2(K+1)\rceil$ scales.
\end{proof}

For a linear map the lemma says that the strictly lower triangular part $T$ of a matrix $A$ satisfies $|T|\le\lceil\log_2K\rceil|A|$.

\section{The upper bound}

\begin{proof}[Proof of Theorem~\ref{thm:up}]
Scale $g$ such that $L=1$. Let $d=x_{i+1}-x_i$ and let $w_k$ be the point before the step in block $k$. Then $d_k=-\nabla_kg(w_k)$, and the descent lemma in each block gives $g(x_i)-g(x_{i+1})\ge|d|^2/2$. By Lemma~\ref{lem:dyadic}(a), $|\nabla g(x_i)|\le(1+m)|d|$. Let $D_i=g(x_i)-g^*$. All iterates lie in the level set of $x_0$, so by convexity $D_i\le R_0|\nabla g(x_i)|\le(1+m)R_0|d|$. Together
\[D_i-D_{i+1}\ge\frac{D_i^2}{2(1+m)^2R_0^2},\qquad\text{so}\qquad\frac1{D_{i+1}}\ge\frac1{D_i}+\frac1{2(1+m)^2R_0^2}.\]
Start with $D_0\le R_0^2/2$. A different order of the blocks in each cycle changes nothing.
\end{proof}

\paragraph{Other step sizes.} Let $L_k$ be the Lipschitz constant of $\nabla_kg$ in block $k$, and let the steps be $1/P_k$ with $P_k\ge L_k$. Let $S=\sum_kP_k|d_k|^2$ and $b=\sqrt{\max_kP_k}+mL/\sqrt{\min_kP_k}$. The decrease in a cycle is at least $S/2$, and $|\nabla g(x_i)|\le b\sqrt S$. So
\[g(x_r)-g^*\le\frac{2b^2R_0^2}r\le4\Bigl(\max_kP_k+\frac{m^2L^2}{\min_kP_k}\Bigr)\frac{R_0^2}r .\]
In \cite{SH} the quantity $\min\{KL^2,(\sum_kL_k)^2\}$ stands in the place of $m^2L^2$. If $\sum_kL_k$ is of order $L$, that bound is the better one.

\paragraph{Separable convex terms.} Let $G=g+\sum_kh_k(x^k)$ with convex $h_k$, constraint sets included, and proximal steps with $P_k\ge L_k$. Let $m'=\lceil\log_2(K+1)\rceil$ and $b'=\sqrt{\max_kP_k}+m'L/\sqrt{\min_kP_k}$. Let $x'$ be the point after a cycle from $x$. The condition for the proximal step, convexity of $g$ at $x'$ and Lemma~\ref{lem:dyadic}(b) give
\[G(x')-G^*\le\sum_k\ip{\nabla_kg(x')-\nabla_kg(w_k)-P_kd_k}{x'^k-x^{*k}}\le b'\sqrt S\,R_0,\]
where $R_0$ refers to $G$. Also $G(x)-G(x')\ge S/2$. With $D_i=G(x_i)-G^*$ this is $D_i-D_{i+1}\ge D_{i+1}^2/(2b'^2R_0^2)$. In each cycle $D$ is halved, or $1/D$ grows by at least $1/(4b'^2R_0^2)$. One of the two happens in at least $r/2$ of the first $r$ cycles, so $D_r\le\max\{2^{-r/2}D_0,\,8b'^2R_0^2/r\}$.

\section{The lower bound}

Let $L=1$ and $K\ge64$. Let $t=\lfloor K/4\rfloor$ and $0<\eps\le1/30000$. Let $A$ be the symmetric circulant matrix with eigenvalue $a(l)$ on the Fourier vector of frequency $l$ modulo $K$, where
\[a(l)=1\ \text{ for }|l|<t,\qquad a(\pm t)=\eps,\qquad a(l)=\tfrac12\ \text{ for all other }l .\]
All diagonal entries of $A$ equal some $\delta\in[\eps,1]$. Let $T$ be the strictly lower triangular part, so $T+T^{\mathsf T}=A-\delta I$, and $|T|\le m$ by Lemma~\ref{lem:dyadic}. Let $v=K^{-1/2}(e^{2\pi itk/K})_k$, let $N$ be the real span of $\re v$ and $\im v$, $\Pi$ the orthogonal projection onto $N$ and $Q=I-\Pi$. Then $A$ commutes with $\Pi$, equals $\eps$ on $N$, and is at least $\frac12$ on the range of $Q$.

\begin{lemma}\label{lem:rot}
In a suitable orthonormal basis of $N$, $\Pi(I+T)\Pi=sI+jJ$ with $J=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$, $s\in[\frac12,1]$ and
\[j\ge\frac1{4\pi}\Bigl(\ln\frac{K-5}2-1\Bigr)\ge\frac{\ln K}{8\pi}.\]
\end{lemma}
\begin{proof}
The symmetric part of $T$ is $(A-\delta I)/2$, which is $(\eps-\delta)/2$ on $N$. So $s=1+(\eps-\delta)/2$. The skew part on a plane is a multiple $j$ of $J$, and the order of the basis makes $j\ge0$. Then $j=|\im\ip v{Tv}|$. Let $z_l=e^{2\pi il/K}$, and let $p_n=\frac1K\sum_la(l)z_l^n$ be the entries of the first column. Then $\ip v{Tv}=\frac1K\sum_{n=1}^{K-1}(K-n)p_nz_t^{-n}$. For $z^K=1$, $z\ne1$,
\[\sum_{n=1}^{K-1}(K-n)z^n=-K-\frac K{z-1},\qquad\frac1{z-1}=-\frac12-\frac i2\cot\frac{\arg z}2 .\]
So
\[\im\ip v{Tv}=\frac1{2K}\sum_{l\ne t}a(l)\cot\frac{\pi(l-t)}K .\]
The sum of all these cotangents is $0$, so $a$ can be replaced by $a-\frac12$. The terms with $|l|<t$ give $-\frac12\sum_{n=1}^{2t-1}\cot(\pi n/K)$, where all cotangents are nonnegative since $2t\le K/2$. The term $l=-t$ gives $(\frac12-\eps)\cot(2\pi t/K)\le\frac12\cot(\pi(2t-1)/K)$. Hence
\[j\ge\frac1{4K}\sum_{n=1}^{2t-2}\cot\frac{\pi n}K .\]
Since $\cot x\ge1/x-2/\pi$ on $(0,\pi/2]$, the sum is at least $\frac K\pi\ln(2t-1)-\frac2\pi(2t-2)\ge\frac K\pi(\ln(2t-1)-1)$, and $2t-1\ge(K-5)/2$. The last inequality of the lemma holds at $K=64$, and the difference of its two sides increases with $K$.
\end{proof}

For $K\ge64$ we have $m\le1.7\ln K$, so $m/j\le42.8$ and $(1+m)/j\le49$.

\begin{lemma}\label{lem:slow}
One cycle for $f(x)=x^{\mathsf T}Ax/2$ is $x\mapsto Mx$ with $M=I-(I+T)^{-1}A$. The matrix $M$ has an eigenvalue $\mu=1-\lambda$ with $0<|\lambda|\le2\eps/j$ and $1-|\mu|^2\le8\eps/j^2$.
\end{lemma}
\begin{proof}
We look for solutions of $Ax=\lambda(I+T)x$ with $x=y+z$, $y$ in $N$ and $z$ in the range of $Q$, both complexified. Put $\lambda=\eps/w$ and consider $w$ with $|w-w_0|\le j/2$, $w_0=s+ij$. There $|w|\ge j/2$, $|\lambda|\le2\eps/j$ and $|\lambda|(1+m)\le98\eps\le\frac14$. The part of the equation in the range of $Q$ is
\[(QAQ-\lambda Q(I+T)Q)z=\lambda QTy .\]
Since $QAQ\ge\frac12$ there, the operator on the left has an inverse of norm at most $4$, analytic in $w$. The part in $N$ becomes
\[\Bigl(w-(sI+jJ)-\frac\eps wH(w)\Bigr)y=0,\qquad|H(w)|\le4m^2 .\]
On the circle $|w-w_0|=j/2$ the normal matrix $w-(sI+jJ)$, with eigenvalues $w-w_0$ and $w-\overline{w_0}$, has an inverse of norm $2/j$. The perturbation has norm at most $8\eps m^2/j<j/2$, as $16\eps(m/j)^2<1$. So for $0\le h\le1$ the determinant of $w-(sI+jJ)-h\frac\eps wH(w)$ has no zero on the circle. For $h=0$ it has one zero inside, hence also for $h=1$. The corresponding $y$ is not $0$ and gives an eigenvector $q$ of $M$.

For $d=Mx-x$ we have $-Ax=(I+T)d$, so $f(x)-f(Mx)=\ip d{(I+T)d}-\frac12\ip d{Ad}=(1-\frac\delta2)|d|^2\le|d|^2$ for real $x$, and the same with $f(x)=x^*Ax/2$ for complex $x$. For $x=q$ this gives $f(q)(1-|\mu|^2)\le|\lambda|^2|q|^2\le2|\lambda|^2f(q)/\eps$, since $A\ge\eps$. So $1-|\mu|^2\le8\eps/j^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:low}]
Let $x_0=\re(e^{i\chi}q)$, so $x_r=\re(e^{i\chi}\mu^rq)$. The values of $f(x_r)$ for $\chi$ and $\chi+\pi/2$ add up to $|\mu|^{2r}f(q)$. Choose $\chi$ with $f(x_r)\ge|\mu|^{2r}f(q)/2$. Also $f(x_0)\le f(q)$. On the level set $\eps|x|^2/2\le f(x_0)$, so $R_0^2\le2f(q)/\eps$ and
\[f(x_r)\ge\Bigl(1-\frac{8\eps}{j^2}\Bigr)^r\frac{\eps R_0^2}4 .\]
Take $\eps=\min\{1/30000,\,j^2/(16r)\}$. Then $8\eps r/j^2\le\frac12$, the power is at least $\frac12$, and $f(x_r)\ge\eps R_0^2/8$. Insert $j\ge\ln(K)/(8\pi)$.
\end{proof}

\section{Methods with extrapolation}

Let $h(x)=\sum_kh_k(x^k)$ be proper, lower semicontinuous and $c$-strongly convex with $c\ge0$, and let $x_0$ lie in its domain.

\paragraph{Monotone operators.} Let $F$ be monotone and $L$-Lipschitz, and for $u$ in the domain of $h$ let $\Gap(x;u)=\ip{F(u)}{x-u}+h(x)-h(u)$. The method of \cite[Algorithm 3.1]{SD} evaluates $F^k$ at the current point, adds an extrapolation term and takes a proximal step in block $k$. It has one parameter $\Lh$ and the weights $a_i=(1+cA_{i-1})/(2\Lh)$, $A_i=A_{i-1}+a_i$, $A_0=0$. The output $\tilde x_r$ is the average of the points $x_1,\dots,x_r$ after the cycles with these weights.

\begin{theorem}\label{thm:mono}
With $\Lh=\lceil\log_2(K+1)\rceil L$, for every $r\ge1$ and every $u$ in the domain of $h$,
\[A_r\Gap(\tilde x_r;u)+\frac{1+cA_r}4|u-x_r|^2\le\frac{|u-x_0|^2}2,\qquad A_r\ge\max\Bigl\{\frac r{2\Lh},\ \frac1{2\Lh}\Bigl(1+\frac c{2\Lh}\Bigr)^{r-1}\Bigr\}.\]
\end{theorem}
\begin{proof}
Let $p_i$ be the vector whose block $k$ is $F^k$ at the point used for block $k$ in cycle $i$. In the proof of \cite[Theorem 3.1]{SD} the condition on the blocks is used only in the estimates (3.7) and (3.8) and once more in the last step. Each time it serves to show
\[|F(x_i)-p_i|\le\Lh|x_i-x_{i-1}| .\]
Here this is Lemma~\ref{lem:dyadic}(b) with $w_1=x_{i-1}$ and $w_{K+1}=x_i$. Young's inequality, which is applied there block by block, is applied to the whole vector. All other steps do not use the condition.
\end{proof}

If $F$ is the gradient of a convex function $f$, the same bound holds for $(f+h)(\tilde x_r)-(f+h)(u)$ \cite[Corollary 1]{SD}.

\paragraph{The accelerated method.} Let $f$ be convex with $L$-Lipschitz gradient, and let $x^*$ minimize $f+h$. The method of \cite[Algorithm 1]{LSD} has one parameter $\Lh$, and its weights satisfy $a_i^2/A_i=2(1+cA_{i-1})/(5\Lh)$. If $\Lh$ is the constant of a condition on the blocks, $(f+h)(y_r)-(f+h)(x^*)\le|x_0-x^*|^2/(2A_r)$ with $A_r\ge r^2/(10\Lh)$ \cite[Theorem 1]{LSD}.

\begin{theorem}\label{thm:acc}
Let $K\ge2$. With $\Lh=\sqrt2\lceil\log_2K\rceil L$, for every $r\ge1$,
\[(f+h)(y_r)-(f+h)(x^*)\le\frac{5\sqrt2\,\lceil\log_2K\rceil L|x_0-x^*|^2}{r^2}.\]
\end{theorem}
\begin{proof}
The proof in \cite{LSD} uses the condition on the blocks for two purposes. The first is the inequality $f(y)\le f(x)+\ip{\nabla f(x)}{y-x}+\Lh|y-x|^2/2$ in (14). It holds with $L$, and $L\le\Lh$. The second, in (17), (18) and the last step, is the estimate
\[|\nabla f(x_i)-p_i|^2\le\tfrac12\Lh^2|y_i-x_i|^2 .\]
The blocks of $p_i$ are taken at points that run from $x_i$ to $y_i$, with the blocks replaced in the order $K,\dots,1$. So Lemma~\ref{lem:dyadic}(a), with the blocks numbered in this order, gives $|\nabla f(x_i)-p_i|\le\lceil\log_2K\rceil L|y_i-x_i|$. All other steps do not use the condition.
\end{proof}

Theorems~\ref{thm:mono} and~\ref{thm:acc} contain Theorem~\ref{thm:ext}. The error bound of the accelerated cyclic method after $r$ cycles is within a factor of order $\log K$ of the one for the accelerated full gradient method after $r$ steps. The number of cycles for a given error is larger by a factor of order $\sqrt{\log K}$.

\section*{Numerical checks}
Scripts that check Lemma~\ref{lem:dyadic} on random functions that are not quadratic, the construction of Theorem~\ref{thm:low} for $K$ up to $600$, and both methods with extrapolation for $K$ up to $100$ are in the folder
\begin{center}\url{https://github.com/ssenge/LAIF/tree/main/laif/cyclic-descent-log-squared}.\end{center}
The folder also contains results in terms of the start distance for the method without extrapolation.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{BT} A.~Beck, L.~Tetruashvili. On the convergence of block coordinate descent type methods. \emph{SIAM Journal on Optimization} 23, 2013.
\bibitem{SH} R.~Sun, M.~Hong. Improved iteration complexity bounds of cyclic block coordinate descent for convex problems. \emph{Advances in Neural Information Processing Systems}, 2015. arXiv:1512.04680.
\bibitem{SD} C.~Song, J.~Diakonikolas. Cyclic coordinate dual averaging with extrapolation. \emph{SIAM Journal on Optimization}, 2023. arXiv:2102.13244.
\bibitem{LSD} C.~Y.~Lin, C.~Song, J.~Diakonikolas. Accelerated cyclic coordinate dual averaging with extrapolation for composite convex optimization. \emph{International Conference on Machine Learning}, 2023. arXiv:2303.16279.
\end{thebibliography}
\end{document}